\documentclass[11pt]{article}
\usepackage{amssymb, amsmath, amsthm, graphicx, hyperref}
\usepackage[left=1in,top=1in,right=1in]{geometry}
\usepackage{tikz}
\date{}
\allowdisplaybreaks

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{remark}[theorem]{Remark}
\counterwithin{equation}{section}

\title{On the Steiner ratio conjecture of Gilbert and Pollak}
\author{Ji Zeng}
\hypersetup{pdftitle={On the Steiner ratio conjecture of Gilbert and Pollak},pdfauthor={Ji Zeng}}

\begin{document}

\maketitle

\begin{abstract}
Let $P$ be a finite set of points in the Euclidean plane, and let $L_s(P)$ and $L_m(P)$ denote the lengths of a Steiner minimum tree and a minimum spanning tree on $P$, respectively.
In 1968, Gilbert and Pollak conjectured that $L_s(P)\geq (\sqrt{3}/2)L_m(P)$.
In this paper we communicate a proposed proof of this conjecture.
The argument was discovered by ChatGPT.
\end{abstract}

\section{Introduction}

Let $P$ be a set of $n$ points in the Euclidean plane. What is the minimum length of a connected network containing $P$?
If we are only allowed to join pairs of points in $P$ by straight line segments, then clearly we are asking for the length of a \emph{minimum spanning tree} on $P$.
However, if we are allowed to introduce other points, then we can sometimes do better.
For example, let $P$ consist of the three vertices of a unit equilateral triangle.
A minimum spanning tree on $P$ has length $2$, while joining the three vertices to the center of the triangle gives us a tree of length $\sqrt{3}$.

Following Du and Hwang~\cite{DH}, we call a shortest tree interconnecting $P$, where we are allowed to introduce other points, a \emph{Steiner minimum tree} on $P$.
We call the points in $P$ \emph{regular points} and the additional vertices of the tree \emph{Steiner points}.
We use $\mathrm{SMT}(P)$ and $\mathrm{MST}(P)$ to denote a Steiner minimum tree and a minimum spanning tree on $P$, respectively, and $l(T)$ to denote the length of a tree $T$.
Let $L_s(P)=l(\mathrm{SMT}(P))$ and $L_m(P)=l(\mathrm{MST}(P))$.
The \emph{Steiner ratio} of the Euclidean plane is defined as
\begin{equation*}
    \rho=\inf_P\frac{L_s(P)}{L_m(P)},
\end{equation*}
where the infimum is taken over all finite sets $P$ of at least two points in the plane.

The above example shows that $\rho\leq \sqrt{3}/2$.
In 1968, Gilbert and Pollak~\cite{GP} conjectured that $\rho=\sqrt{3}/2$.
Chung and Graham~\cite{CG} proved that $\rho\geq 0.824$.
In 1990, Du and Hwang~\cite{DH} announced a proof of the conjecture.
However, gaps in their proof were pointed out by Ivanov and Tuzhilin~\cite{IT,IT2}.
Recently, Ke, Huang, Shu, He, Gai, and Wang~\cite{Ke} reported a lower bound of $0.8559$, and Tomar~\cite{Tomar} reported a lower bound of $0.8564$.

The main result of this paper is the following theorem.
\begin{theorem}\label{main}
    For every finite nonempty set $P$ of points in the Euclidean plane, we have
    \begin{equation*}
        L_s(P)\geq \frac{\sqrt{3}}{2}L_m(P).
    \end{equation*}
\end{theorem}

Together with the example of the equilateral triangle, Theorem~\ref{main} gives $\rho=\sqrt{3}/2$.

We briefly describe the idea of the proof of Theorem~\ref{main}.
Suppose that $T$ is an $\mathrm{SMT}(P)$ and all the regular points are leaves of $T$.
We would like to replace the edges of $T$ by segments joining pairs of regular points.
To this end we put $T$ in a disk with the regular points on its boundary and construct a locally convex piecewise linear function whose graph bends along the edges of $T$.
Keeping the boundary values fixed, we take the largest locally convex function.
It turns out that the graph of this function bends only along segments joining pairs of regular points.

How do we choose a spanning tree from these segments?
We round the gradient of the new function on each face to a point of a triangular lattice.
We keep a segment if the two gradients on its sides become different after rounding.
We show that the expected total length of the segments we keep is at most $(2/\sqrt{3})l(T)$.
The main difficulty is to show that they connect all the regular points.
In fact, two different regions determined by $T$ can have the same gradient even before the rounding (see Figure~\ref{same}).
To overcome this difficulty, we consider the restrictions of the two functions to lines in two different directions.

\section{Full Steiner trees}\label{full}

If $n=1$, then $L_s(P)=L_m(P)=0$. Hence we may assume that $n\geq 2$.
We recall some well-known properties of an $\mathrm{SMT}(P)$ (see e.g.~\cite{GP,DH}).
We may assume that its edges are straight line segments, any two of which intersect only at a common endpoint.
Every leaf is a regular point, any two edges incident to the same vertex form an angle of at least $120^\circ$, and every Steiner point has degree three.
Indeed, if two edges form an angle $\theta<120^\circ$ at a vertex $v$, we can take a point at distance $\epsilon$ from $v$ on the angle bisector, join it to $v$ and move the two ends of the edges at $v$ to this point.
The change in length is $(1-2\cos(\theta/2))\epsilon+o(\epsilon)<0$ for sufficiently small $\epsilon>0$.
This also rules out crossings, since we can first make a crossing a vertex.
We can clearly delete a Steiner point of degree one and suppress one of degree two.

After deleting and suppressing such vertices, a tree has at most $n-2$ Steiner points for $n\geq 2$, by counting degrees.
Hence there are only finitely many possible tree topologies.
For each of them we can minimize the sum of the edge lengths with all the Steiner points in the convex hull of $P$, since projection onto the convex hull does not increase distances.
By compactness the minimum is attained, and we can contract edges of length zero.
This also justifies the existence of an $\mathrm{SMT}(P)$.

As in~\cite{DH}, a tree interconnecting $P$ and satisfying the above degree and angle conditions is called a \emph{Steiner tree} (ST).
An ST is \emph{full} if it has exactly $n-2$ Steiner points, or equivalently, if all its regular points are leaves.
Cutting an $\mathrm{SMT}(P)$ at the regular points of degree at least two, we obtain edge-disjoint full STs $T_1,\dots,T_k$.
Let $P_i$ be the set of regular points of $T_i$.
Since the union of the $\mathrm{MST}(P_i)$'s connects $P$, we have
\begin{equation}\label{split}
    L_s(P)=\sum_{i=1}^k l(T_i) \qquad\text{and}\qquad
    L_m(P)\leq \sum_{i=1}^k L_m(P_i).
\end{equation}
Therefore, it suffices to show that for every plane full ST $T$ on $P$,
\begin{equation}\label{target}
    L_m(P)\leq \frac{2}{\sqrt{3}}l(T).
\end{equation}
Here a tree drawn in the plane is said to be \emph{plane} if its edges intersect only at common endpoints.
The case $n=2$ is trivial. From now on, let $T$ be a plane full ST on $n\geq 3$ regular points.

We say that two regular points are \emph{adjacent} if they are consecutive on the boundary of a sufficiently small neighborhood of $T$, as in~\cite{DH}.
More precisely, we go around $T$ counterclockwise, traversing each edge twice, once in each direction.
We label the regular points as $p_1,p_2,\dots,p_n$ in the order we encounter them, where the subscripts are taken modulo $n$.
One may want to join $p_i$ and $p_{i+1}$ by a straight line segment for each $i$.
Notice that such a segment may cross an edge of $T$ (see Figure~\ref{adjacent}).
We shall use the following construction instead.

\begin{lemma}\label{disk}
    There exists a closed topological disk $D$ containing $T$ such that $T$ meets $\partial D$ precisely at $p_1,\dots,p_n$, in this order.
    There is a continuous map $p:D\to\mathbb R^2$ which agrees with the given drawing on $T$ and is an orientation-preserving local isometry in the interior of $D$.
    The boundary of $D$ consists of finitely many straight line segments, each of whose endpoints is mapped to a regular point.
\end{lemma}

We use the intrinsic metric on $D$.
A neighborhood of a boundary point is a Euclidean sector, and $p$ maps it to the plane in polar coordinates.
We allow the angle of such a sector to be greater than $2\pi$.
In particular, $p$ need not be one-to-one.
When referring to a straight line segment in $D$, we mean a segment which is straight in these local coordinates.

\begin{proof}[Proof of Lemma~\ref{disk}]
    Cut the plane along $T$, keeping the two sides of every edge separate.
    More precisely, take the completion of $\mathbb R^2\setminus T$ with respect to its intrinsic metric.
    Each interior point of an edge gives rise to two boundary points with angles $180^\circ$.
    Each Steiner point gives rise to three boundary points with angles $120^\circ$, and each regular point gives rise to one boundary point with angle $360^\circ$.
    The resulting surface is homeomorphic to the complement of an open disk in the plane.
    Indeed, a sufficiently small closed neighborhood of $T$ consisting of disks around the vertices and thin strips along the edges is a disk, as can be seen by adding one leaf at a time.
    Cutting it along $T$ gives an annulus whose inner boundary is exactly the walk described above.

    Consider the universal cover of this surface, which is homeomorphic to a closed half-plane.
    Its boundary is a doubly infinite repetition of the walk around $T$.
    Take two consecutive occurrences of regular points on this boundary, say $a$ and $b$, corresponding to $p_i$ and $p_{i+1}$.
    Let $I$ be the boundary interval between $a$ and $b$, and let $\gamma$ be a shortest path from $a$ to $b$ in the cover.
    Such a path exists by the Hopf--Rinow theorem for length spaces (see e.g.~Theorem~2.4 in~\cite{Lang}).
    Indeed, the cut surface is complete and locally compact, and so is its cover with the induced length metric.
    To see completeness of the cover, project a Cauchy sequence to the cut surface and take an evenly covered neighborhood containing a ball about the limit.
    Any two sufficiently late terms can be joined by a path so short that its projection stays in this ball.
    Hence the sequence eventually stays in one lift of the neighborhood and converges.

    The path $\gamma$ is simple. It cannot pass through a boundary point with angle $120^\circ$, since otherwise we can shorten it near that point.
    If $\gamma$ meets the interior of a side of the boundary, then it has to follow this side up to both ends, by straightness in a half-disk.
    This is also impossible since at least one of the two ends corresponds to a Steiner point.
    Therefore, $\gamma$ can only meet the boundary at occurrences of regular points.
    It meets only finitely many of them by compactness, and is straight between any two consecutive ones.

    In particular, $\gamma$ and $I$ meet only at $a$ and $b$.
    By the Jordan--Schoenflies theorem, they enclose a closed disk $D_i$ in the half-plane.
    Its interior is disjoint from the boundary of the half-plane, even if $\gamma$ meets that boundary outside $I$.
    The interval $I$ corresponds to a simple path in $T$, since the walk never retraces an edge immediately except at a regular point.

    For each $i$, take a separate copy of $D_i$ and identify its interval $I$ with the corresponding path in $T$.
    We make no other identifications.
    In particular, if $\gamma$ passes through a third regular point, we keep this occurrence separate from the point of $T$.
    See Figure~\ref{adjacent}.
    Along the interior of each edge of $T$ we have glued two half-disks, and at each Steiner point we have glued three sectors of angle $120^\circ$.
    At a regular point the two sectors from the two neighboring disks are joined along the edge of $T$ incident to this point.
    Hence we obtain a compact orientable surface with one boundary component.
    Each $D_i$ deformation retracts onto $I$ while fixing $I$ pointwise, as can be seen by mapping the pair to a square and its bottom side.
    Thus the surface deformation retracts onto $T$ and has Euler characteristic one, so it is a disk.
    The projections to the plane agree on the identified paths and give us the desired map $p$.
\end{proof}

\begin{figure}[ht]
    \centering
    \begin{tikzpicture}[x=0.210cm,y=0.36373cm,line join=round,line cap=round]
        \coordinate (z) at (0,0);
        \coordinate (A) at (20,0);
        \coordinate (B) at (-10,10);
        \coordinate (C) at (3,3);
        \coordinate (p) at (-2,-2);
        \coordinate (q) at (0,-4);
        \coordinate (r) at (30,-4);
        \coordinate (s) at (35,1);
        \coordinate (t) at (33,3);
        \fill[cyan!12] (z)--(A)--(C)--(B)--cycle;
        \draw[dashed] (A)--(B);
        \draw[cyan!65!black,thick] (A)--(C)--(B);
        \draw[semithick] (A)--(z)--(B) (z)--(p)--(q)--(r)--(s)--(t)--(C);
        \foreach \v/\xx/\yy in {p/-3/-2,q/-1/-5,r/31/-5,s/36/1,t/34/4}{
            \draw[semithick] (\v)--(\xx,\yy);
            \fill (\xx,\yy) circle (1.45pt);
            \fill[white] (\v) circle (1.4pt);
            \draw (\v) circle (1.4pt);
        }
        \filldraw[fill=white] (z) circle (1.5pt) node[below right] {$v$};
        \fill (A) circle (1.6pt) node[below] {$A$}
              (B) circle (1.6pt) node[above] {$B$}
              (C) circle (1.6pt) node[above right] {$C$};
        \draw (11,3) circle (3.3pt);
    \end{tikzpicture}
    \caption{The regular points $A$ and $B$ are adjacent. The segment $AB$ crosses the edge incident to $C$. The shaded region represents $D_i$ for the path $A,v,B$ in $T$.}
    \label{adjacent}
\end{figure}

\begin{remark}\label{coordinates}
    In Figure~\ref{adjacent} we write $(s,t)$ for the point $(s,\sqrt{3}t)$.
    Let $v=(0,0)$, $A=(20,0)$, $B=(-10,10)$, and $C=(3,3)$.
    The Steiner points on the path from $v$ to $C$, excluding $v$, are
    \begin{equation*}
        (-2,-2),\quad (0,-4),\quad (30,-4),\quad (35,1),\quad (33,3).
    \end{equation*}
    Their remaining neighbors are $(-3,-2),(-1,-5),(31,-5),(36,1)$, and $(34,4)$, respectively.
    The segment $AB$ meets the last edge of the path at $(11,3)$.
    On the other hand, the interior of the quadrilateral $vACB$ is disjoint from $T$, so the path $A,C,B$ can be used to close up the path $A,v,B$ in the cover.
    Its length is $2\sqrt{316}$.
    For every regular point $E$ other than $A,B,C$, we have $d(A,E)+d(E,B)>2\sqrt{316}$ by a direct calculation.
    Since a shortest path can turn only at regular points, it has to pass through $C$.
\end{remark}

Let $D_1,\dots,D_n$ be the closed disks in the proof of Lemma~\ref{disk}, and let $\gamma_i$ be the arc of $\partial D$ from $p_i$ to $p_{i+1}$ in $D_i$.
Notice that $D_i$ contains exactly two regular points of $T$, namely $p_i$ and $p_{i+1}$.
We use the same letter for a regular point and its position in the plane when there is no confusion.

For every $1\leq i\leq n$, let $q_i$ be the unit vector pointing from the neighbor of $p_i$ to $p_i$.
Let $R$ be the counterclockwise rotation by $90^\circ$ about the origin.
We have
\begin{equation}\label{identities}
    \sum_{i=1}^n q_i=0,\qquad
    \sum_{i=1}^n p_i\cdot Rq_i=0,\qquad
    \sum_{i=1}^n p_i\cdot q_i=l(T).
\end{equation}
Indeed, for each edge $AB$ of $T$, assign the unit vector $e$ pointing from $A$ to $B$ to the endpoint $B$, and $-e$ to $A$.
The three vectors assigned to each Steiner point sum up to zero.
Now the three equalities follow from $e+(-e)=0$, $(B-A)\cdot Re=0$, and $(B-A)\cdot e=d(A,B)$, respectively.

Set $y_0=0$ and $h_0=0$. For $1\leq i\leq n$, define
\begin{equation}\label{increments}
    y_i=y_{i-1}+Rq_i \qquad\text{and}\qquad h_i=h_{i-1}+p_i\cdot Rq_i.
\end{equation}
By~\eqref{identities}, $y_n=y_0$ and $h_n=h_0$.
Let $b_i(X)=y_i\cdot X-h_i$ for $X\in\mathbb R^2$.
For each $x\in D_i$, we define
\begin{equation*}
    u_0(x)=b_i(p(x)).
\end{equation*}

\begin{lemma}\label{initial}
    The function $u_0$ is well-defined, continuous, and locally convex in the interior of $D$.
    For each oriented edge of $T$ with unit direction vector $e$, the gradient of $u_0$ on its left minus that on its right is $Re$.
\end{lemma}
\begin{proof}
    Let $AB$ be an edge oriented from $A$ to $B$, and let $D_i$ and $D_j$ be the two disks on its right and left, respectively.
    After deleting $AB$, the regular points in the component containing $B$ are precisely $p_{i+1},\dots,p_j$ in cyclic order.
    Summing the vectors assigned to the vertices in this component as in~\eqref{identities}, we obtain
    \begin{equation*}
        y_j-y_i=R\sum_{k=i+1}^j q_k=Re \qquad\text{and}\qquad
        h_j-h_i=\sum_{k=i+1}^j p_k\cdot Rq_k=B\cdot Re.
    \end{equation*}
    Therefore, $b_j(X)-b_i(X)=(X-B)\cdot Re$, which vanishes on $AB$ and is positive to its left.
    This proves the first two assertions and local convexity at every interior point of an edge.
    Local convexity at a Steiner point follows by considering nearby parallel segments avoiding that point and taking a limit.
\end{proof}

We will also need the following observation concerning the vectors $y_i$.
For each Steiner point of $T$, draw an abstract triangle with the three vertices corresponding to the three disks $D_i$ containing this point, in counterclockwise order.
Each side of this triangle corresponds to one of the three edges incident to the Steiner point.
Whenever two Steiner points are joined by an edge, glue the corresponding triangles along the sides representing this edge, matching the labels.
Since the Steiner points induce a tree in $T$, we obtain a triangulation $\Delta$ of a disk with all its vertices on the boundary.
All the occurrences of $D_i$ give rise to a single vertex of $\Delta$, since the Steiner points in $D_i$ form a path.
We label this vertex by $i$.

Map each vertex $i$ of $\Delta$ to $y_i$, extending the map linearly on each triangle.
By Lemma~\ref{initial}, the three successive sides of the image of a triangle are $Re_1,Re_2,Re_3$, where $e_1,e_2,e_3$ are the unit vectors pointing away from the corresponding Steiner point in counterclockwise order.
Hence each triangle is mapped to a unit equilateral triangle with the same orientation.
In particular, for every simple cycle $i_1,i_2,\dots,i_k,i_{k+1}=i_1$ in $\Delta$, oriented counterclockwise in the disk, we have
\begin{equation}\label{area}
    \frac12\sum_{j=1}^k\det(y_{i_j},y_{i_{j+1}})>0.
\end{equation}
Indeed, the left hand side is the sum of the signed areas of the images of the triangles enclosed by the cycle, since the contributions from the interior edges cancel.
Notice that the images of different vertices of $\Delta$ can coincide.

\begin{figure}[ht]
    \centering
    \begin{tikzpicture}[x=1.65cm,y=1.65cm,line join=round,line cap=round]
    \begin{scope}[xshift=-3cm]
        \foreach \a [count=\k from 0] in {120,180,240,300,360,420}{
            \coordinate (z\k) at (\a:1);
            \coordinate (t\k) at (\a:1.28);
        }
        \coordinate (r) at (.25,.8660254);
        \coordinate (l) at (-.25,.8660254);
        \fill[cyan!12] (z0)--(z1)--(z2)--(z3)--(z4)--(z5)--cycle;
        \draw[densely dashed] (t0)--(t1)--(t2)--(t3)--(t4)--(t5)--(r)--(l)--cycle;
        \draw[semithick] (l)--(z0)--(z1)--(z2)--(z3)--(z4)--(z5)--(r);
        \foreach \k in {0,...,5}{
            \draw[semithick] (z\k)--(t\k);
            \filldraw[fill=white] (z\k) circle (1.4pt);
            \fill (t\k) circle (1.5pt);
        }
        \fill (r) circle (1.5pt) (l) circle (1.5pt);
        \node at (0,0) {$D_h$};
        \node at (-.33,1.34) {$D_i$};
        \node at (.33,1.34) {$D_j$};
        \draw[thin] (-.33,1.20)--(-.465,.943) (.33,1.20)--(.465,.943);
    \end{scope}
    \begin{scope}[xshift=3cm]
        \foreach \a [count=\k from 0] in {90,150,210,270,330,390}{
            \coordinate (f\k) at (\a:1);
        }
        \draw[semithick] (f0)--(f1)--(f2)--(f3)--(f4)--(f5)--cycle;
        \foreach \k in {1,...,5}{
            \draw (0,0)--(f\k);
            \fill (f\k) circle (1.5pt);
        }
        \draw[cyan!65!black,very thick] (0,0)--(f0);
        \fill (0,0) circle (1.55pt) (f0) circle (1.55pt);
        \node at (0,1.24) {$y_i=y_j$};
        \node at (.34,.005) {$y_h$};
    \end{scope}
    \end{tikzpicture}
    \caption{A full ST and the corresponding images of the triangles of $\Delta$. The dashed lines indicate $\partial D$. The two edges $hi$ and $hj$ of $\Delta$ are mapped to the same segment.}
    \label{same}
\end{figure}

For example, consider five consecutive sides of a regular hexagon.
At each vertex add a short edge pointing away from the center, and at each of the two ends of the path add a short edge along the missing side, as in Figure~\ref{same}.
The two regular points on the missing side are consecutive and the two unit vectors pointing towards them along their incident edges are opposite.
Hence $y_i=y_j$ for the two distinct indices $i,j$ indicated in the figure.

\section{A subdivision of the disk}\label{subdivision}

Let $v_1,\dots,v_m$ be the vertices on $\partial D$, including the $n$ regular points and all the intermediate occurrences of regular points on the paths $\gamma_i$.
We label them so that $v_i=p_i$ for $1\leq i\leq n$. From now on the indices of these vertices are not taken modulo $n$.
For $n<i\leq m$, let $p_i=p(v_i)$ and $q_i=0$.
In particular, $p_i$ may equal $p_j$ for some $j\leq n$, but $v_i$ and $v_j$ are distinct vertices of $D$.
A \emph{chord} of $D$ is a straight line segment joining two boundary vertices with its relative interior contained in the interior of $D$.

\begin{lemma}\label{envelope}
    Among all continuous functions on $D$ which are locally convex in the interior of $D$ and agree with $u_0$ on $\partial D$, there is a largest one $u$.
    The points in the interior of $D$ at which $u$ is not locally affine form the union of the relative interiors of finitely many chords, no two of which intersect in the interior of $D$.
\end{lemma}
\begin{proof}
    First notice that a straight line segment through any interior point of $D$ can be extended in both directions until it hits $\partial D$.
    Indeed, its image under $p$ is straight and $p(D)$ is bounded, so its length is bounded.
    By compactness the segment has limiting endpoints, and if either of them is an interior point we can extend the segment further.

    Let $u$ be the pointwise supremum of all the functions in the statement of the lemma.
    Since each such function is convex on every segment as above, it is bounded from above by the maximum $M$ of $u_0$ on $\partial D$.
    Also, $u\geq u_0$ by Lemma~\ref{initial}.
    Hence $u$ is finite and locally convex, and consequently continuous, in the interior of $D$.
    At a point $a\in\partial D$, take a sufficiently small sector of radius $r$ centered at $a$.
    By convexity along each radius, for every point $x$ of the sector at distance $t$ from $a$ we have
    \begin{equation*}
        u_0(x)\leq u(x)\leq u_0(a)+\frac{t}{r}(M-u_0(a)).
    \end{equation*}
    This implies continuity at $a$. Therefore $u$ itself satisfies the required conditions.

    We next show that if $u$ is not locally affine at an interior point $x$, then $x$ lies on a whole segment of such points.
    In what follows we use $p$ as local coordinates, and write $b$ for an affine function of these coordinates.
    Let $F_b$ be the set of interior points $z$ such that $u(z)=b(z)$ and $u\geq b$ in a neighborhood of $z$.
    In any open convex coordinate neighborhood meeting $F_b$, we have $u\geq b$ throughout the neighborhood, since a local minimum of a convex function is a minimum.
    In particular, in this neighborhood $F_b$ is convex and relatively closed.

    We claim that if $z\in F_b$ and $B$ is a closed round disk centered at $z$ contained in such a neighborhood, then
    \begin{equation}\label{contact}
        z\in\mathrm{conv}(F_b\cap\partial B).
    \end{equation}
    Otherwise there is an affine function $a$ which is positive at $z$ and strictly negative on $F_b\cap\partial B$.
    If this intersection is empty we simply take $a=1$.
    For sufficiently small $\epsilon>0$, we have $b+\epsilon a<u$ on $\partial B$ by compactness.
    Replacing $u$ inside $B$ by $\max\{u,b+\epsilon a\}$, we obtain a function which agrees with $u$ in a neighborhood of $\partial B$ and is strictly larger at $z$.
    This contradicts the choice of $u$, proving~\eqref{contact}.

    Now let $x$ be an interior point at which $u$ is not locally affine.
    Take a supporting plane to the graph of $u$ at $x$ in a small convex neighborhood, given by an affine function $b$.
    Then $x$ is a boundary point of $F_b$ in this neighborhood.
    Take a supporting line to $F_b$ through $x$.
    By~\eqref{contact}, both endpoints of the diameter of a small disk centered at $x$ along this line belong to $F_b$.
    Indeed, all the points of $F_b$ on the circle lie in the same closed half-plane, so only these two endpoints can be used to express $x$ as a convex combination.
    Hence the whole diameter lies on the boundary of $F_b$.
    At each point of this diameter $u$ fails to be locally affine, since otherwise $u-b$ would be affine and attain a local minimum there, and thus vanish in a neighborhood.

    We can continue the diameter along the same line in both directions until we reach $\partial D$.
    To see this, suppose the continuation along the boundary of $F_b$ stops at an interior point $w$.
    Take a round coordinate neighborhood of radius $2r$ centered at $w$ and a point $z$ on the segment already obtained at distance less than $r/2$ along it from $w$.
    A supporting line to $F_b$ at $z$ in this neighborhood has to contain the segment near $z$, since $F_b$ contains points of the segment on both sides of $z$.
    Applying~\eqref{contact} to the disk of radius $r$ centered at $z$, we extend the segment past $w$, a contradiction.

    Suppose that one endpoint of the resulting segment is in the relative interior of a side of $\partial D$.
    In a small half-disk about this endpoint we have $u\geq b$, with equality at the endpoint by continuity.
    Since $u=u_0$ is affine on this side, we have equality on the whole diameter of the half-disk.
    By convexity we have equality on the triangle spanned by this diameter and a nearby interior point of the segment.
    Thus $u$ is locally affine at some interior points of the segment, a contradiction.
    Hence the segment is a chord.

    If two such chords cross, a supporting plane at their crossing agrees with $u$ along both chords near the crossing, since $u$ is affine along each of them.
    By convexity it agrees with $u$ on the convex hull of these two small segments, again a contradiction.
    Two chords sharing an open segment coincide by uniqueness of straight continuation.
    Finally, two distinct chords with the same endpoints would enclose a disk.
    The coordinate perpendicular to their common image line would be constant on the boundary of this disk, which is impossible since it has no local extremum in the interior.
    The same argument applies to a chord and a boundary side with the same endpoints.
    Since there are only finitely many pairs of boundary vertices, this finishes the proof.
\end{proof}

Let $G$ be the graph drawn in $D$ consisting of all the chords in Lemma~\ref{envelope} and all the sides of $\partial D$.
Each chord cuts one face into two. Hence all the faces inside $D$ are disks bounded by simple cycles.
On each open face $F$ of $G$, $u$ is affine in the coordinates given by $p$, since it is locally affine and $F$ is connected.
Let $y_F$ be its gradient.
On the outside of each boundary edge contained in $\gamma_i$, we use $b_i$ as the affine function and $y_i$ as its gradient.

\begin{lemma}\label{weights}
    For every edge $v_jv_k$ of $G$, oriented from $v_j$ to $v_k$, the difference between the gradients on its left and right is
    \begin{equation}\label{jump}
        y_{\mathrm{left}}-y_{\mathrm{right}}=c_{jk}R(p_k-p_j)
    \end{equation}
    for some $c_{jk}=c_{kj}\geq 0$.
    Moreover, writing $d_{jk}=d(p_j,p_k)$, we have
    \begin{equation}\label{force}
        \sum_{k:\,v_jv_k\in E(G)}c_{jk}(p_j-p_k)=q_j
        \qquad\text{and}\qquad
        \sum_{v_jv_k\in E(G)}c_{jk}d_{jk}^2=l(T).
    \end{equation}
\end{lemma}
\begin{proof}
    For a chord,~\eqref{jump} follows from continuity and local convexity of $u$.
    For a side on $\gamma_i$, notice that $u\geq u_0=b_i$ just inside the side and $u=b_i$ on the side, giving the same conclusion with $c_{jk}\geq 0$.

    Orient all the edges incident to $v_j$ away from $v_j$ and consider them in counterclockwise order through the interior angle of $D$ at $v_j$.
    Summing~\eqref{jump} over these edges, the left hand sides telescope to $y_{j-1}-y_j=-Rq_j$ if $j\leq n$, and to $0=-Rq_j$ otherwise.
    This holds even when the angle at $v_j$ is larger than $2\pi$, since we go through the entire sector.
    Applying $R$ gives the first equality in~\eqref{force}.
    Taking the scalar product with $p_j$ and summing over $j$, we obtain
    \begin{equation*}
        \sum_{v_jv_k\in E(G)}c_{jk}d_{jk}^2
        =\sum_{j=1}^m p_j\cdot q_j=l(T),
    \end{equation*}
    where the last equality follows from~\eqref{identities}.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{rounding}

Let $\mathcal{E}$ be the set of unit direction vectors of the edges of $T$, taking both orientations of each edge.
Since the three edges at every Steiner point form angles of $120^\circ$, $\mathcal{E}$ consists of six vectors equally spaced on the unit circle.
Let $\Lambda$ be the triangular lattice generated by $R\mathcal{E}$.
By~\eqref{increments}, $y_i\in\Lambda$ for every $1\leq i\leq n$.

Let $\alpha=\sqrt{3}/2$ and let $\|\cdot\|$ be the norm whose unit ball is the regular hexagon with vertex set $R\mathcal{E}$.
We use $|\,\cdot\,|$ for the Euclidean norm.
Since the hexagon has inradius $\alpha$ and its sides are perpendicular to the vectors in $\mathcal{E}$, we have
\begin{equation}\label{hexagon}
    \|y\|=\frac{1}{\alpha}\max_{e\in\mathcal{E}}|y\cdot e|,
    \qquad |y|\leq\|y\|\leq\frac{1}{\alpha}|y|.
\end{equation}

Consider the dual graph of the subdivision of $D$ in Section~\ref{subdivision}.
More precisely, we put a vertex in each face of $G$ inside $D$ and join two such vertices if the corresponding faces share a chord.
For each side of $\partial D$ we add a new leaf adjacent to the vertex corresponding to the face incident to this side.
We denote the resulting graph by $T^*$.
Notice that $T^*$ is a tree, since each chord cuts one face into two.
For each vertex $F$ of $T^*$ we have already defined a vector $y_F$, where $y_F=y_i$ if $F$ is the leaf corresponding to a side on $\gamma_i$.

The following lemma is inspired by the proof of de Wet~\cite{deWet} for point sets on a triangular lattice.
\begin{lemma}\label{round}
    We can simultaneously round the vectors $y_F$ to random vectors $z_F\in\Lambda$ such that
    \begin{enumerate}
        \item $\|y_F-z_F\|<1$ for every $F$, and $z_F=y_F$ whenever $y_F\in\Lambda$,
        \item for every edge $FF'$ of $T^*$, we have
        \begin{equation*}
            \Pr(z_F\neq z_{F'})\leq\|y_F-y_{F'}\|.
        \end{equation*}
    \end{enumerate}
\end{lemma}
\begin{proof}
    Take three alternate vertices $a_1,a_2,a_3$ of the hexagon and let $\pi:\mathbb R^3\to\mathbb R^2$ be the linear map sending the three standard basis vectors to $a_1,a_2,a_3$, respectively.
    Let $\mathbf{1}=(1,1,1)$.
    Since $a_1+a_2+a_3=0$, we have $\ker\pi=\mathbb R\mathbf{1}$.
    Moreover, $\pi(\mathbb Z^3)=\Lambda$ and the image of the unit ball of the $\ell_1$ norm is exactly the hexagon.
    Hence for $x=(x_1,x_2,x_3)$ we have
    \begin{equation}\label{median}
        \|\pi(x)\|=\min_{t\in\mathbb R}\sum_{i=1}^3|x_i-t|
        =\max_i x_i-\min_i x_i,
    \end{equation}
    where the minimum is attained when $t$ is the median of $x_1,x_2,x_3$.

    For each vertex $F$ of $T^*$ choose $x_F\in\mathbb R^3$ such that $\pi(x_F)=y_F$ and for every edge $FF'$ of $T^*$,
    \begin{equation*}
        \|x_F-x_{F'}\|_1=\|y_F-y_{F'}\|.
    \end{equation*}
    Indeed, we can start with an arbitrary choice at a root and choose the remaining vectors one by one using~\eqref{median}, since $T^*$ is a tree.

    Take a real number $t$ uniformly at random from $[0,1)$, and for all $F$ let
    \begin{equation*}
        z_F=\pi\big(\lfloor x_F+t\mathbf{1}\rfloor\big),
    \end{equation*}
    where the floor is taken coordinatewise.
    By~\eqref{median}, $\|y_F-z_F\|$ is the difference between the largest and the smallest of the three fractional parts of the coordinates of $x_F+t\mathbf{1}$, which is strictly less than one.
    If $y_F\in\Lambda$, the three fractional parts are equal, so $z_F=y_F$.

    For any two real numbers $a,b$, we have
    \begin{equation*}
        \Pr(\lfloor a+t\rfloor\neq\lfloor b+t\rfloor)\leq |a-b|.
    \end{equation*}
    Indeed, by symmetry we may assume that $a\leq b$. If $b-a\geq 1$, we are done. Otherwise, the two integers are different precisely when the fractional part of $a+t$ is at least $1-(b-a)$, which happens with probability $b-a$.
    Now if $z_F\neq z_{F'}$, the two triples of integers in the definition of $z_F$ and $z_{F'}$ differ in at least one coordinate.
    Summing the above bound over the three coordinates, we obtain
    \begin{equation*}
        \Pr(z_F\neq z_{F'})\leq\|x_F-x_{F'}\|_1=\|y_F-y_{F'}\|.\qedhere
    \end{equation*}
\end{proof}

For a fixed choice of $t$, let $G'$ be the spanning subgraph of $G$ consisting of those edges for which the corresponding edge $FF'$ of $T^*$ satisfies $z_F\neq z_{F'}$.
We would like to show that $v_1,\dots,v_n$ lie in the same connected component of $G'$.
Notice that if the vectors $y_1,\dots,y_n$ are pairwise distinct, then clearly no path in $T^*$ on which $z_F$ is constant can join two leaves corresponding to sides on different arcs $\gamma_i$ and $\gamma_j$.
We will show that the same is true even when $y_i=y_j$.

Fix $y_*\in\{y_1,\dots,y_n\}$ and $e\in\mathcal{E}$.
For $1\leq i\leq n$, let
\begin{equation*}
    k_i=\frac{(y_i-y_*)\cdot e}{\alpha},\qquad
    K_e=\bigcup_{i:\,k_i=0}D_i.
\end{equation*}
Since $Re'\cdot e\in\{0,\alpha,-\alpha\}$ for every $e'\in\mathcal{E}$, all the $k_i$'s are integers.
Moreover, if $D_i$ and $D_j$ have a common edge, then $|k_i-k_j|\leq 1$ by Lemma~\ref{initial}.
In particular, at each Steiner point the three integers differ pairwise by at most one.

\begin{lemma}\label{parallel}
    Let $y_i=y_j=y_*$.
    Suppose that there is a path in the interior of $D$ from an interior point of $D_i$ to an interior point of $D_j$ such that
    \begin{equation}\label{small}
        |(y_F-y_*)\cdot e|<\alpha
    \end{equation}
    for every face $F$ of $G$ whose closure meets the path.
    Then $D_i$ and $D_j$ are in the same connected component of $K_e$.
\end{lemma}
\begin{proof}
    Let $x$ be an arbitrary point on the path.
    Consider the maximal straight line segment through $x$ in direction $e$ in the interior of $D$.
    Parametrize it by arc length with endpoints $a,b$ on $\partial D$, and use $x$ also for the corresponding parameter.
    On this segment consider the functions
    \begin{equation*}
        w_0=\frac{u_0-y_*\cdot p}{\alpha}
        \qquad\text{and}\qquad
        w=\frac{u-y_*\cdot p}{\alpha}.
    \end{equation*}
    Both functions are convex and piecewise linear.
    Indeed, the segment can meet each nonparallel edge of $T$ or $G$ at most once, as can be seen by applying $p$.
    If the segment overlaps an edge, they coincide up to an endpoint of one of them by uniqueness of straight continuation.

    We have $w\geq w_0$ with equality at $a$ and $b$.
    Also, by~\eqref{small}, both one-sided derivatives of $w$ at $x$ are strictly between $-1$ and $1$.
    Therefore,
    \begin{equation*}
        w'_{0,+}(a)\leq w'_+(a)\leq w'_-(x)<1,\qquad
        w'_{0,-}(b)\geq w'_-(b)\geq w'_+(x)>-1.
    \end{equation*}
    On the other hand, on each part of the segment lying in $D_i$ the slope of $w_0$ is the integer $k_i$.
    These slopes are nondecreasing and at each change the slope increases by at most one, even if the segment passes through a Steiner point.
    If the segment runs along an edge of $T$, then the two integers on its sides are equal.
    It follows that the first slope is at most zero, the last slope is at least zero, and $w_0$ has slope zero on an interval of positive length.
    See Figure~\ref{slopes}.

    By convexity all the intervals of slope zero form a single interval, which lies in one connected component of $K_e$.
    Associate this component with $x$.
    Notice that we can choose a point $x'$ in the interior of the interval with a whole neighborhood contained in this component.
    Indeed, we can avoid the finitely many Steiner points and transversal intersections with the edges of $T$.
    If $x'$ lies on an edge parallel to $e$, both disks incident to the edge belong to $K_e$.

    We claim that the component associated with $x$ is locally constant along the path.
    The closed subsegment from $x$ to $x'$ lies in the interior of $D$.
    We can divide it into finitely many subsegments each contained in an open coordinate disk, with consecutive disks overlapping at the common endpoint.
    Translating the subsegments by the same sufficiently small vector in the plane, we can lift them back to the same coordinate disks, with the common endpoints still in the overlaps.
    Thus for every point on the path sufficiently close to $x$, the parallel segment through it meets the above neighborhood of $x'$.
    On an open subinterval there the slope of $w_0$ is again zero, proving the claim.
    Notice that we do not need the two endpoints on $\partial D$ to vary continuously.

    Therefore the same component is associated with all the points of the path.
    At the two ends of the path it contains $D_i$ and $D_j$, respectively, concluding the proof.
\end{proof}

\begin{figure}[ht]
    \centering
    \begin{tikzpicture}[x=1.42cm,y=.83cm,line join=round,line cap=round]
        \draw[thin,->] (-.25,-.32)--(6.32,-.32);
        \draw[gray,densely dashed] (0,-.32)--(0,3) (6,-.32)--(6,3) (1.3,-.32)--(1.3,2.35);
        \draw[cyan!65!black,thick] (0,3)--(3,1.5)--(6,3);
        \draw[semithick] (0,3)--(1,1)--(2,0)--(4,0)--(5,1)--(6,3);
        \fill[cyan!65!black] (1.3,2.35) circle (1.65pt);
        \node[above] at (4.38,2.23) {$w$};
        \node[below right] at (5.55,2.06) {$w_0$};
        \node[below] at (0,-.32) {$a$};
        \node[below] at (1.3,-.32) {$x$};
        \node[below] at (6,-.32) {$b$};
        \node[above] at (3,.04) {$0$};
        \node at (.27,1.78) {$-2$};
        \node at (1.79,.89) {$-1$};
        \node at (4.31,.86) {$1$};
        \node at (5.28,2.04) {$2$};
    \end{tikzpicture}
    \caption{Illustration of the proof of Lemma~\ref{parallel}. The integers indicate the slopes of $w_0$. Here $w'(x)=-1/2$, and the interval on which $w_0$ has slope zero does not contain $x$.}
    \label{slopes}
\end{figure}

\begin{lemma}\label{different}
    Suppose that $i\neq j$ and $y_i=y_j=y_*$.
    Then for any two nonparallel vectors $e_1,e_2\in\mathcal{E}$, there exists $e\in\{e_1,e_2\}$ such that $D_i$ and $D_j$ are in different connected components of $K_e$.
\end{lemma}
\begin{proof}
    Recall the triangulation $\Delta$ in Section~\ref{full}.
    If $D_i$ and $D_j$ are in the same connected component of $K_e$, we can go from $D_i$ to $D_j$ through a sequence of disks in $K_e$ such that consecutive disks intersect.
    Indeed, otherwise the component can be partitioned into two disjoint nonempty closed sets, since there are only finitely many disks.
    Any two distinct disks meeting at a vertex of $T$ also share an edge of $T$.
    Hence we obtain a path from $i$ to $j$ in $\Delta$ such that the images of all its vertices are on the line
    \begin{equation*}
        (y-y_*)\cdot e=0.
    \end{equation*}

    Suppose we have such a path for both $e_1$ and $e_2$.
    The two paths are edge-disjoint, since the two lines intersect at only one point and each edge is mapped to a segment of length one.
    Thus their union contains a simple cycle.
    Translate the origin to $y_*$.
    For every edge of this cycle, the two endpoints of its image are collinear with the origin.
    Consequently the signed area of the image of the cycle is zero, contradicting~\eqref{area}.
\end{proof}

We remark that in Figure~\ref{same}, if $e$ is parallel to the missing side and $y_*=y_i=y_j$, then $D_i,D_h,D_j$ are all in the same connected component of $K_e$.
This explains why we consider two different directions.

\begin{proof}[Proof of Theorem~\ref{main}]
    We first show that if the vectors $z_F$ are the same along a path in $T^*$ joining two leaves corresponding to sides on $\gamma_i$ and $\gamma_j$, then $i=j$.
    Indeed, by Lemma~\ref{round}, the common vector has to be $y_i=y_j$, say $y_*$.
    For every face $F$ along this path, we have $\|y_F-y_*\|<1$.
    By~\eqref{hexagon},~\eqref{small} holds for every $e\in\mathcal{E}$.
    In the interior of $D$ we can go through these faces in order, crossing the common chords at interior points and staying inside the open faces in between.
    We can start and end sufficiently close to the interiors of the two boundary sides so that the two endpoints are in the interiors of $D_i$ and $D_j$, respectively.
    Applying Lemma~\ref{parallel} to two nonparallel vectors in $\mathcal{E}$, we obtain $i=j$ by Lemma~\ref{different}.

    Suppose that $v_1,\dots,v_n$ do not lie in the same connected component of $G'$.
    Color the vertices in the component of $G'$ containing $v_1$ black and all the other vertices white.
    Consider the subgraph of $T^*$ consisting of the edges corresponding to edges of $G$ with endpoints of different colors.
    Along each of these dual edges $FF'$ we have $z_F=z_{F'}$.
    Moreover, every vertex corresponding to a face has even degree in this subgraph, since the number of color changes along a cycle is even.
    Thus, by counting degrees, each nontrivial component of the subgraph contains an even number of leaves of $T^*$.

    On the other hand, there is some $1\leq i<n$ such that $v_i$ and $v_{i+1}$ have different colors.
    Hence there are an odd number of color changes along $\gamma_i$.
    Some component of the subgraph contains an odd number of leaves corresponding to these changes, and therefore also a leaf corresponding to a side on some $\gamma_j$ with $j\neq i$.
    This contradicts the preceding argument.

    Therefore $v_1,\dots,v_n$ lie in the same connected component of $G'$.
    Identifying the vertices mapped to the same point, we obtain a connected graph on $P$ and hence a spanning tree on $P$ by deleting edges.

    For each edge $v_jv_k$ of $G$, let $FF'$ be the corresponding edge of $T^*$.
    By Lemma~\ref{round},~\eqref{hexagon} and~\eqref{jump}, we have
    \begin{equation*}
        \Pr(v_jv_k\in E(G'))=\Pr(z_F\neq z_{F'})
        \leq\|y_F-y_{F'}\|\leq\frac{1}{\alpha}c_{jk}d_{jk}.
    \end{equation*}
    Consequently, by~\eqref{force},
    \begin{align*}
        L_m(P)&\leq\mathbb E\sum_{v_jv_k\in E(G')}d_{jk}
        =\sum_{v_jv_k\in E(G)}d_{jk}\Pr(v_jv_k\in E(G'))\\
        &\leq\frac{1}{\alpha}\sum_{v_jv_k\in E(G)}c_{jk}d_{jk}^2
        =\frac{2}{\sqrt{3}}l(T).
    \end{align*}
    This proves~\eqref{target}. Applying it to each full ST in~\eqref{split}, we obtain
    \begin{equation*}
        L_m(P)\leq\sum_{i=1}^k L_m(P_i)\leq
        \frac{2}{\sqrt{3}}\sum_{i=1}^k l(T_i)=\frac{2}{\sqrt{3}}L_s(P),
    \end{equation*}
    concluding the proof.
\end{proof}

% References generated with the abbrv bibliography style.

\end{document}